\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A sharp threshold for logical support in the hexagonal color code},pdfauthor={Yan Ru Pei},pdfkeywords={quantum error correction, color codes, erasures, Pauli measurements, homological percolation, sharp thresholds}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\supp}{supp}
\title{A sharp threshold for logical support\\in the hexagonal color code}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 14, 2026\\[4pt]\small\href{https://doi.org/10.5281/zenodo.25218429}{https://doi.org/10.5281/zenodo.25218429}}
\begin{document}
\maketitle

\begin{abstract}
For the hexagonal color code on a torus, include each qubit independently with probability $p$. We prove that the selected set supports no nonzero logical $Z$ class with high probability below $1/2$ and all fifteen with high probability above $1/2$. The result holds for triangular dual lattices with periods $L e_1,L e_2$ whenever $3$ divides $L$. It extends to three-colorable quotients with $120^\circ$ rotational symmetry and shortest period at least three lattice spacings. The transition window at fixed error is at most of order $1/\log n$ for $n$ qubits. We represent a logical class by the changes of a vertex labeling across the two periods. Lattice symmetries then make every nonzero logical orbit span the logical space. The result gives the threshold for a single round of pure $Z$ measurements and for correction of flagged erasures.
\end{abstract}

\section{Logical support and the threshold}

A random set of measured qubits can reveal some of the encoded information while leaving the rest undetermined. On a torus the hexagonal color code encodes four qubits. Why should all four logical degrees of freedom undergo a single transition?

Watanabe, Sasamoto, Han and Trebst study logical support in a monitored color code \cite[Sec.~III]{WSHT}. In the pure $Z$ case they give a numerical threshold near $1/2$ and derive the value $1/2$ assuming a single sharp transition in each Pauli sector. Their argument uses complementarity and the symmetry exchanging $X$ and $Z$. English et al.\ also predict the pure erasure endpoint $1/2$ by a replica calculation for self-dual codes \cite[Sec.~III.3]{ELW}. Complementarity alone allows a range of probabilities in which a random set and its complement each support two independent logical classes. We prove the single transition for the periodic geometry specified below.

Take the triangular lattice with unit basis vectors $e_1,e_2$ at angle $60^\circ$. Write sites in this basis as $(x,y)\in\Z^2$. The elementary triangles are the translates of
\[
 \{0,e_1,e_2\}
 \quad\text{and}\quad
 \{e_1,e_2,e_1+e_2\}.
\]
Our main example has period lattice $\Lambda=L\Z^2$ with $L$ a positive multiple of three. In general we allow a rank-two period lattice $\Lambda\subset\Z^2$ such that
\begin{itemize}
\item every period preserves the color $c(x,y)=x-y\pmod 3$,
\item $R\Lambda=\Lambda$ for the $120^\circ$ rotation $R(x,y)=(-x-y,x)$,
\item every nonzero period has Euclidean length at least three.
\end{itemize}
The last condition keeps each site and its six neighbors distinct. Let $S$ and $Q$ be the sites and triangles of the quotient. There are $n=|Q|=2|S|$ qubits, one on each triangle. Each site gives an $X$ check and a $Z$ check on its six incident triangles. In the dual honeycomb lattice these are the checks around a hexagon.

Let $D\colon\F^S\to\F^Q$ sum the three site labels on each triangle. Then $D^\top D=0$, since each site belongs to six triangles and neighboring sites share two. Write
\[
 B=\im D,\qquad V=B^\perp/B=\ker D^\top/\im D.
\]
A $Z$ operator commutes with all $X$ checks exactly when its support vector lies in $B^\perp$. Multiplication by $Z$ checks adds a vector of $B$. Thus $V$ is the space of logical $Z$ classes. For $M\subseteq Q$ put
\[
 W(M)=\{[z]\in V: z\in B^\perp,\ \supp z\subseteq M\}.
\]
Here membership means there exists such a representative, as in \cite[Eqs.~(12)--(15)]{WSHT}. Write $\Prob_p$ for the law in which each triangle belongs to $M$ independently with probability $p$.

\begin{theorem}\label{thm:main}
For every such torus, $\dim V=4$. There is an absolute constant $a>0$ such that for $0\le t\le 1/2$,
\begin{equation}\label{eq:tails}
 \Prob_{1/2-t}\{W(M)\ne 0\}
 =\Prob_{1/2+t}\{W(M)\ne V\}
 \le 624\,n^{-at}.
\end{equation}
At $p=1/2$,
\begin{equation}\label{eq:midpoint}
 \Prob_{1/2}\{W(M)=0\}=\Prob_{1/2}\{W(M)=V\}\ge 5^{-4}.
\end{equation}
\end{theorem}

In particular, for any fixed $0<\varepsilon<1/2$, the probability of supporting any given nonzero class rises from at most $\varepsilon$ to at least $1-\varepsilon$ within distance $\log(624/\varepsilon)/(a\log n)$ of $1/2$ on either side, for sufficiently large $n$. The same bounds hold simultaneously for all classes in the sense of \eqref{eq:tails}. This excludes an interval of intermediate ranks in the large-volume limit. It leaves the critical exponent and the limiting rank distribution at $1/2$ open.

Bombin and Martin-Delgado describe the logical strings on the torus by two independent colors and two cycles \cite[Eqs.~(5)--(8)]{BMD}. We give a labeling construction that makes the lattice action on the quotient $V$ explicit, including for even $L$. This calculation supplies the irreducibility needed in the approach of Duncan, Kahle and Schweinhart to homological percolation \cite[Lemma~10 and Proposition~13 in the preprint]{DKS}. We use their idea of passing from positive probability of nonzero image to positive probability of full image, with a direct estimate uniform in the number of translations.

\section{How lattice symmetries act on logical classes}

On the infinite lattice let $\widetilde D$ be the same triangle sum and set $K=\ker\widetilde D$. Its elements are the relations among checks of one Pauli type. Li et al.\ describe the three nonzero relations and the translation cycling them \cite[Secs.~II and IV.3]{Li}. We recall the calculation in these coordinates.

A labeling in $K$ assigns values to the three colors with sum zero. Indeed, across an edge the two opposite sites have the same label, since both triangle sums vanish. They also have the same color. Starting with the three labels on one triangle and following adjacent triangles proves the assertion. Conversely every such assignment works. Thus $\dim K=2$ and all its elements are $\Lambda$-periodic. Lifting periodic labelings now gives $\dim\ker D=2$. Consequently
\[
 \dim V=n-2\dim B=2|S|-2(|S|-2)=4.
\]

\begin{lemma}\label{lem:periods}
The logical space $V$ is naturally isomorphic to
$\Hom_{\F}(\Lambda/2\Lambda,K)$.
For an affine lattice symmetry $g(u)=Au+b$ preserving the period lattice in the sense $A\Lambda=\Lambda$, the action on a map $h$ is
\begin{equation}\label{eq:action}
 (g h)(\lambda)=g_K\big(h(A^{-1}\lambda)\big),
 \qquad g_K k=k\circ g^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
Regard $h$ as an additive map $\Lambda\to K$. On the plane choose a site labeling $f$ whose change along a period is
\begin{equation}\label{eq:twist}
 f(u+\lambda)+f(u)=h(\lambda)(u).
\end{equation}
Choose $f$ arbitrarily on one representative of each site and extend by \eqref{eq:twist}. The equation then holds at every $u$, by additivity and the periodicity of each element of $K$.

The triangle labeling $\widetilde D f$ is periodic because its change along $\lambda$ is $\widetilde D h(\lambda)=0$. It descends to a vector $z\in B^\perp$, since the identity $\widetilde D^{\top}\widetilde D=0$ holds locally by the same incidence count. Two choices of $f$ differ by a periodic labeling, so $h\mapsto[z]$ is well defined and linear. If $z=Ds$, adding the periodic lift of $s$ to $f$ gives a labeling in $K$. It is periodic, forcing $h=0$. The map is injective and both spaces have dimension four.

Acting on labelings by $f\mapsto f\circ g^{-1}$ commutes with taking triangle sums, with the induced permutation of triangles. Substituting in \eqref{eq:twist} gives \eqref{eq:action}.
\end{proof}

The domain here is the period lattice modulo twice itself. For instance, $Le_1,Le_2$ give a basis modulo $2\Lambda$ even when both vanish modulo $2\Z^2$.

\begin{lemma}\label{lem:spans}
Every nonzero class has a spanning orbit under lattice symmetries. The same group acts transitively on the qubits.
\end{lemma}
\begin{proof}
Translation by $e_1$ cycles the three colors and inversion $u\mapsto -u$ exchanges two of them. Both act trivially on $\Lambda/2\Lambda$. The three nonzero elements of $K$ are distinguished by their unique zero color. Thus these symmetries give all permutations of the three nonzero elements of $K$ independently of the periods.

The rotation $R$ preserves each color. On the period lattice it satisfies $R^2+R+I=0$. Hence on $\Lambda/2\Lambda$ and its dual the induced action has order dividing three and fixes no nonzero vector. In particular it cycles the three nonzero linear functionals on $\Lambda/2\Lambda$.

A rank-one map is a product $k\ell$ of a nonzero $k\in K$ and a nonzero linear functional $\ell$ on the period space. Its orbit contains all such products, which span. For a rank-two map $h$, take a transposition $s$ of the nonzero elements of $K$ acting trivially on periods. The map $I+s$ has a one-dimensional kernel. Thus $h+sh$ has rank one and belongs to the invariant span of the orbit of $h$. This proves the assertion in both cases.

Translations act transitively on triangles of each orientation, and inversion exchanges the orientations.
\end{proof}

For $\Lambda=L\Z^2$ one can also use the reflection $(x,y)\mapsto(x+y,-y)$. It fixes the colors and interchanges the period classes of $Le_2$ and $L(e_1+e_2)$. The proof above requires only the rotation, translations and inversion. For more general periods the rotation can fail to descend, and the orbit argument would then require a separate check.

\section{From symmetry to a sharp threshold}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The dot product induces a nondegenerate pairing on $V$, since the radical of its restriction to $B^\perp$ is $B$. We first check complementarity,
\begin{equation}\label{eq:clean}
 W(M)^\perp=W(Q\setminus M).
\end{equation}
Indeed, write $E_M$ for the coordinate subspace supported in $M$. A representative $z\in B^\perp$ annihilates $W(M)$ exactly when
\[
 z\in (B^\perp\cap E_M)^\perp=B+E_{Q\setminus M}.
\]
This says precisely that adding an element of $B$ makes $z$ supported off $M$. In particular the two probabilities in \eqref{eq:tails} are equal at complementary parameters.

At $p=1/2$ the sets $M$ and $Q\setminus M$ have the same law. Their supported dimensions sum to four, so $\E_{1/2}\dim W(M)=2$. By convexity,
\[
 \sum_{0\ne v\in V}\Prob_{1/2}\{v\in W(M)\}
 =\E_{1/2}\big[2^{\dim W(M)}-1\big]\ge 3.
\]
Some $v$ therefore belongs to $W(M)$ with probability at least $1/5$. Each member of its orbit has the same probability, since $W(gM)=gW(M)$ and the law is invariant. By Lemma~\ref{lem:spans} we can select a basis $v_1,\ldots,v_4$ in the orbit.

Each event $\{v_i\in W(M)\}$ is increasing under inclusion of $M$. The Harris inequality for product measure gives
\[
 \Prob_{1/2}\{W(M)=V\}
 \ge \prod_{i=1}^4\Prob_{1/2}\{v_i\in W(M)\}\ge 5^{-4}.
\]
For completeness, two increasing indicators have nonnegative covariance by induction on the number of coordinates. Conditional on the last bit this holds by induction, and the conditional expectations are increasing functions of that one bit, so their covariance is also nonnegative. Iterating with intersections proves the product bound. Equation~\eqref{eq:clean} gives the other half of \eqref{eq:midpoint}.

Let $F(p)=\Prob_p\{W(M)=V\}$. This increasing event is invariant under a transitive group of coordinate permutations by Lemma~\ref{lem:spans}. The sharp-threshold inequality of Graham and Grimmett \cite[Theorem~3.2 in the journal version]{GG} yields, for $0<p<1$,
\[
 F'(p)\ge a\log n\,\min\{F(p),1-F(p)\}
 \ge a\log n\,F(p)(1-F(p)).
\]
Indeed the uniform measure on the binary cube is positive, monotonic and invariant. Its tilt in their equation~(3.1) is product measure of density $p$, so their factor $\xi_p/[p(1-p)]$ is one.

The empty and full configurations show that $0<F(p)<1$ in the interior. Integrating the derivative of $\log(F/(1-F))$ from $1/2$ to $1/2+t$ gives, for $0\le t<1/2$,
\[
 1-F(1/2+t)\le \frac{1-F(1/2)}{F(1/2)}\,n^{-at}
 \le 624\,n^{-at}.
\]
At $t=1/2$ the left side vanishes. This proves \eqref{eq:tails}.
\end{proof}

\section{Measurements and erasures}

\begin{corollary}\label{cor:operational}
A single round of $Z$ measurements on $M$ determines $\dim W(M)$ independent logical $Z$ eigenvalues. Erasure of $M$ with locations known is exactly correctable if and only if $W(M)=0$. Thus for fixed $p<1/2$ the measurements reveal no logical information and the erasure is correctable, both with probability tending to one as $n\to\infty$. For fixed $p>1/2$ the measurements determine four independent logical $Z$ eigenvalues and the erasure is uncorrectable, both with probability tending to one.
\end{corollary}

\begin{proof}
The $X$ and $Z$ checks have identical support spaces. Each contributes $\dim B$ independent stabilizers, so the code has dimension $2^{n-2\dim B}=2^4$. A Pauli operator that anticommutes with a check has zero compression to the code, by conjugation with that check. A commuting Pauli has its two support vectors in $B^\perp$ and acts by the corresponding pair of logical classes, up to phase. A nonzero class acts nonscalarly, since the nondegenerate pairing gives an anticommuting logical operator of the opposite type.

Products of the measured $Z$ operators that commute with the checks realize exactly $W(M)$, and their eigenvalues follow from the record. To see that these exhaust its information, write the projector of a record $y\in\F^M$ as
\[
 2^{-|M|}\sum_{z\in E_M}(-1)^{y\cdot z|_M} Z(z),
\]
where $Z(z)$ is the Pauli product on $\supp z$. On compression only $z\in B^\perp$ contribute. The record probabilities therefore depend only on the joint distribution of a basis of $W(M)$. All assignments of signs to that basis occur on the code, since dual logical $X$ operators flip the signs independently.

For the erasure claim, the relevant condition is scalar compression of every operator supported in $M$, the erasure case of the Knill--Laflamme criterion \cite[Theorem~3.2 in the preprint]{KL}. Here is a direct verification. If $W(M)=0$, every Pauli on $M$ compresses to zero or a scalar on the code. By linearity this holds for every operator on $M$. Write the encoding isometry as $\sum_i |i\rangle_M\otimes U_i$. Applying scalar compression to matrix units gives $U_i^\dagger U_j=c_{ij}I$. Diagonalizing the positive matrix $(c_{ij})$ by a basis change on $M$ makes the nonzero $U_i$ proportional to isometries with mutually orthogonal ranges. After erasure one can distinguish these ranges and invert the corresponding isometry. Conversely, if $W(M)\ne 0$, a logical $Z$ supported on $M$ has two encoded eigenstates of opposite signs. Tracing out $M$ kills the cross term between them, by conjugation with this $Z$, so the two opposite relative phases of their equal superposition cannot be distinguished. Exact recovery is impossible.
\end{proof}

Exchanging $X$ and $Z$ gives the same result for pure $X$ measurements. For pure $Y$ measurements the support vector $z$ occurs in both Pauli components. The commuting products thus have logical classes $([z],[z])$ for $[z]\in W(M)$, and the same projector argument applies with the known Pauli phases. This gives the pure-axis symmetry of \cite[Sec.~III]{WSHT}. Mixed measurement axes and additional unflagged errors require different support tests.

\end{document}